\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\eps}{\varepsilon}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\mathrm d}
\newcommand{\norm}[1]{\lVert #1\rVert}
\title{A Uniform Detuning Floor for Two Principal Near-Extremal Kerr Modes}
\author{Lin Tao\\ \small Independent Researcher, Shanghai, China\\ \small \href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}\quad ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
The leading near-horizon frequency ladder of Kerr predicts cancellation in the cubic signed combination \(2\omega_{220}-\overline{\omega}_{220}-\omega_{221}\), whereas exterior reflection produces a nonzero floor in the matched equation. We prove that the floor persists for the actual separated spin-\(-2\), \(\ell=m=2\) boundary problem at sufficiently small positive distance from extremality. A uniformly normalized radial Wronskian differs from the two-power matching equation by \(O(\sqrt{\eps})\), where \(\eps=\sqrt{1-a^2}\) in mass-one units, uniformly over the complex scaled frequency disks and the winding reflection phase. Rouch\'e's theorem then locates two simple local principal roots, and their detuning divided by the first overtone damping is bounded above and strictly away from zero. The result is local in spin and concerns frequencies only.
\end{abstract}

\section{Introduction and statement}
For a time dependence \(e^{-\ii\omega t+\ii m\phi}\), the conjugated frequency enters with sign \(-\bar\omega\). This convention is relevant to cubic mode products, as in the separated nonlinear framework of Khera and Yang \cite{khera}. Here we examine only the corresponding linear spectral denominator, not its source or residue. Zhang \cite[Supplement S4, (S14)--(S18), Table S8]{zhang} already derives a reflected nonzero detuning floor in the matched near-extremal equation. In particular the matched leading range for \((2,2)\) is approximately \(1.045\cdot10^{-5}\) to \(1.693\cdot10^{-5}\) in units of the overtone damping. Our purpose is not to reassign priority for that floor, but to control the passage from the actual full radial and angular boundary conditions to this matched equation, with an error uniform in the reflection phase. A finite sequence of computed roots or the cancellation in a reflection-free frequency ladder cannot alone establish such a uniform assertion.

Set \(M=1\), \(a=\sqrt{1-\eps^2}\), \(r_+=1+\eps\), \(\Omega_H=a/[2(1+\eps)]\) and \(\kappa=\eps/[2(1+\eps)]\). We fix \(s=-2\), \(\ell=m=2\). Frequencies are parameterized by \(\omega=m\Omega_H+\kappa w\). The regular angular eigenvalue at \(a\omega=1\) is denoted \(A_*\), and
\[
 d^2=\frac{7m^2}{4}-(s+1/2)^2-A_*.
\]
Below we prove \(1.9<d<2.4\). Write \(B_{\min}=e^{-4\pi}/3\), \(B_{\max}=2e^{-3.8\pi}\).

\begin{theorem}
There is \(\eps_0>0\) such that for each \(0<\eps\le\eps_0\) the full separated Kerr problem has simple roots \(\omega_n\), \(n=0,1\), in the local principal neighborhoods
\[
 w=m-d-\ii(n+1/2)+b,\qquad |b|<10^{-3}.
\]
More precisely each root is unique on a moving disk of radius \(0.05B\) with centers given in Section~\ref{sec:roots}, where \(B\in(B_{\min},B_{\max})\) is independent of \(\eps\). These roots can be tracked continuously throughout this interval, and satisfy
\[
 B_{\min}\le
 \frac{|2\omega_0-\bar\omega_0-\omega_1|}{-\operatorname{Im}\omega_1}
 \le 7B_{\max}.
\]
The cutoff is specified by finite uniform transfer constants, not evaluated numerically. The labels are local principal throat-pole labels, with no assertion of global continuation from low spin.
\end{theorem}

\section{Exact separated equations and limiting solutions}
The regular angular equation, with \(c=a\omega\) and \(v=\cos\theta\), is
\[
 \frac{\dd}{\dd v}(1-v^2)\frac{\dd S}{\dd v}
 +\left[c^2v^2-2csv+s+A-\frac{(m+sv)^2}{1-v^2}\right]S=0 .
\]
At \(c=0\) the fixed-\(m\) self-adjoint problem has eigenvalues
\(\ell(\ell+1)-s(s+1)\), lowest \(4\), next \(10\). The angular operator at \(c=1\) differs by the bounded multiplier \(-v^2-4v\in[-5,3]\). Min--max gives \(A_*\ge-1\), second eigenvalue at least \(5\). The regular spherical trial \((1+v)^2\) has squared-density moments \(2/3,11/21\) for \(v,v^2\), respectively. Hence \(A_*\le17/21\); the gap is greater than four and the stated interval for \(d\) follows. On the circle of radius one around \(A_*\), the resolvent of the self-adjoint operator at one has norm at most one. For complex \(c\) close to one, the change of multiplier has norm at most \(|c^2-1|+4|c-1|<1/2\). A Neumann resolvent and rank-one Riesz projection give a unique regular analytic angular eigenvalue \(A(c)\), with \(A(c)-A_*=O(|c-1|)\) on a smaller fixed disk. We always use this actual angular branch.

On the two fixed \(b\)-disks \(|b|\le10^{-3}\), slightly enlarged for analytic bounds, set \(w=m-d-\ii(n+1/2)+b\). Uniformly, \(\omega=m/2+O(\eps)\), \(c=1+O(\eps)\) and
\(\lambda=A(c)+a^2\omega^2-2am\omega=\lambda_*+O(\eps)\), \(\lambda_*=A_*-3m^2/4\).
For \(x=r-1>\eps\), the exact radial spin-\(s\) Teukolsky equation is
\begin{equation}\label{eq:rad}\begin{gathered}
 \Delta R''+(s+1)\Delta'R'
 +\left[\frac{K^2-2\ii sxK}{\Delta}
       +4\ii s\omega(1+x)-\lambda\right]R=0,\\
 \quad
 \Delta=x^2-\eps^2,\quad K=((1+x)^2+a^2)\omega-am.
\end{gathered}\end{equation}
The physical horizon condition is ingoing, and the infinity condition is the analytic outgoing solution. The latter will be constructed below so that the full lower-half-plane condition is unambiguous.

\subsection{Inner limit}
Set \(z=x/\eps\) and \(t=(z-1)/2\). Exactly
\(K/\eps=w+\omega(z-1)[2+\eps(z+1)]\), since \(K(r_+)=\eps w\).
At \(\eps=0\) the scaled equation becomes
\begin{equation}\label{eq:inner}
 t(t+1)R_{tt}+(s+1)(2t+1)R_t
 +\left[\frac{(w+2mt)^2-2\ii s(1+2t)(w+2mt)}{4t(t+1)}
       +2\ii sm-\lambda_*\right]R=0.
\end{equation}
The physical ingoing exponent at \(t=0\) is \(\alpha=-s-\ii w/2\) (also for the exact equation), consistent with \(\Delta^{-s}e^{-\ii(\omega-m\Omega_H)r_*}\), where \(r_*\) is the Kerr tortoise coordinate. The other index is \(\ii w/2\).

Define
\[
 \beta=-s+\ii w/2-\ii m,\quad
 a_h=1/2-s-\ii m-\ii d,\quad b_h=1/2-s-\ii m+\ii d,\quad
 c_h=1-s-\ii w .
\]
Substitution of \(R=t^\alpha(1+t)^\beta F(t)\) in \eqref{eq:inner} yields
\(t(t+1)F''+[c_h+(1+a_h+b_h)t]F'+a_hb_h F=0\), using
\(\lambda_*=m^2-(s+1/2)^2-d^2\). Thus the normalized ingoing limit is
\[
 R_{\rm in}^0=t^\alpha(1+t)^\beta\,{}_2F_1(a_h,b_h;c_h;-t).
\]
Let \(P_0=-s-1/2\), \(p_\pm=P_0\pm\ii d\). At large positive \(t\) the two powers \(t^{p_\pm}\) have coefficients
\begin{equation}\label{eq:I}
 I_+=\frac{\Gamma(c_h)\Gamma(2\ii d)}{\Gamma(b_h)\Gamma(c_h-a_h)},
 \qquad
 I_-=\frac{\Gamma(c_h)\Gamma(-2\ii d)}{\Gamma(a_h)\Gamma(c_h-b_h)} .
\end{equation}
The hypergeometric connection formula gives these powers with analytic coefficient corrections in \(1/t\) of order \(O(1/t)\), also after one logarithmic derivative. Here \(c_h-a_h=-n+2\ii d-\ii b\), \(c_h-b_h=-n-\ii b\). In particular \(I_+\) is bounded away from zero on the fixed disks; \(I_-\) may vanish without singularity.

\subsection{Outer limit}
At \(\eps=0,\omega=m/2\), \(K=mx(1+x/2)\), and \eqref{eq:rad} becomes
\begin{equation}\label{eq:outer}
 x^2R''+2(s+1)xR'
 +[m^2-\lambda_*+(m^2+\ii sm)x+m^2x^2/4]R=0 .
\end{equation}
Inserting \(R=x^{p_+}e^{\ii mx/2}F(-\ii mx)\) gives the Kummer equation
\(\zeta F_{\zeta\zeta}+(b_f-\zeta)F_\zeta-a_fF=0\) with
\(a_f=1/2+s+\ii d-\ii m\), \(b_f=1+2\ii d\).
Select \(U(a_f,b_f,-\ii mx)\), using \(\arg(-\ii m)=-\pi/2\). The normalized outgoing limit is
\[
 R_{\rm out}^0=N_f x^{p_+}e^{\ii mx/2}U(a_f,b_f,-\ii mx),
 \qquad N_f=(-\ii m)^{a_f}.
\]
At infinity its outgoing asymptotic has coefficient one and power \(x^{-2s-1+\ii m}\). At small positive \(x\) its \(p_\pm\)-power coefficients are
\begin{equation}\label{eq:O}
 O_+=N_f\frac{\Gamma(-2\ii d)}{\Gamma(1/2+s-\ii m-\ii d)},\qquad
 O_-=N_f(-\ii m)^{-2\ii d}
       \frac{\Gamma(2\ii d)}{\Gamma(1/2+s-\ii m+\ii d)} .
\end{equation}
Both nonzero; the Kummer connection gives \(O(x)\) coefficient corrections also after a log derivative. These standard connection identities are used with the actual limiting angular value, not rounded separation constants.

\section{Uniform comparison of actual boundary solutions}
We now prove that the physical Wronskian is uniformly close to the matching determinant. All estimates are uniform on the two complex \(b\)-disks and sufficiently small positive \(\eps\); analytic initial-data comparisons use a fixed small complex \(\eps\)-disk with \(a=\sqrt{1-\eps^2}\) regular. Constants can depend on the fixed mode and fixed disks.

\subsection{Horizon initial data}
The exact scaled equation near \(t=0\) can be written \(t^2R''+tP(t)R'+Q(t)R=0\) with analytic coefficients on a fixed disk \(|t|<1/2\) (the other near singular point is \(-1\)). The normalized ingoing series \(R=t^\alpha\sum_{j\ge0}c_jt^j\), \(c_0=1\), obeys
\[
 j(j+\alpha-\ii w/2)c_j
 =-\sum_{k=1}^j[(j-k+\alpha)P_k+Q_k]c_{j-k},
\]
where the subscript denotes Taylor coefficient. The real part of \(\alpha-\ii w/2=-s-\ii w\) exceeds \(0.49\) on the disks, so the denominator has modulus at least \(j^2\). Uniform Cauchy bounds on \(P_k,Q_k\) at a fixed smaller radius \(\rho\) give \(|c_j|\le C\sum_{k=1}^j\rho^{-k}|c_{j-k}|\). Choosing \(\rho_1=\rho/(2+2C)\) gives \(|c_j|\le\rho_1^{-j}\) by induction. The function and first derivative converge uniformly at \(t=\rho_1/2\), analytically in parameters. Continue on a fixed nonsingular interval to \(t=1/2\), or \(z=2\), by the actual ODE. Compact analytic bounds via Gronwall and Cauchy's estimate yield difference \(O(\eps)\) from the normalized limiting values and derivatives there. This does not require uniform control in the original physical coordinate at the coalescing horizon.

\subsection{Outgoing initial data by analytic continuation}
Take a fixed sufficiently large \(R_0\) and the quadrant \(\operatorname{Re}x\ge R_0,\operatorname{Im}x\ge0\). In the divided radial equation \(R''+p_rR'+q_rR=0\) the exact expressions satisfy
\[
 p_r=2(s+1)/x+O(x^{-3}),\qquad
 q_r=\omega^2+(4\omega^2+2\ii s\omega)/x+O(x^{-2})
\]
uniformly in a fixed small complex parameter neighborhood of \((a,\omega,\lambda)=(1,1,\lambda_*)\), with \(\operatorname{Re}\omega>1/2\). Set \(R=e^{\ii\omega x}x^\gamma V\), \(\gamma=-2s-1+2\ii\omega\). Substitution cancels the constant and \(1/x\) residuals:
\[
 V''+(2\ii\omega+2\gamma/x+p_r)V'+J(x)V=0,\qquad J=O(x^{-2}).
\]
For \(I(x)=e^{2\ii\omega x}x^{2\gamma}\Delta^{s+1}\), this is \((IV')'=-IJV\). Construct its outgoing solution by
\begin{equation}\label{eq:vol}
 V(x)=1-\int_x^{x+\ii\infty}\int_u^{u+\ii\infty}
       \frac{I(v)}{I(u)}J(v)V(v)\,\dd v\,\dd u .
\end{equation}
For \(v=u+\ii l\), \(l\ge0\), the ratio is bounded by \(Ce^{-l}(1+l)^C\): the exponential uses \(\operatorname{Re}\omega>1/2\), the power arguments are bounded and \(|\Delta|\) is comparable to \(|x|^2\). As \(|v|\ge|u|\), the inner integral is bounded by \(C|u|^{-2}\norm{V}_\infty\). The outer integral of \(|x+\ii l|^{-2}\) is at most \(C/R_0\). Enlarge \(R_0\) so the integral operator has norm at most \(1/2\). Its Neumann series gives the bounded holomorphic solution, analytic in the parameters, with \(\norm{V}_\infty\le2\). Writing the integrals in nonnegative ray parameters gives locally uniform integrable majorants, justifying holomorphy. Anchored contour differentiation gives \(V'=I^{-1}\int_x^{x+\ii\infty}IJV\), so the actual equation holds, with \(V-1=O(1/|x|)\) and \(V'=O(|x|^{-2})\), also on the positive real boundary.

For \(\operatorname{Im}\omega>0\) this is the uniquely normalized decaying outgoing solution on the positive real axis: two such solutions have a radial Wronskian decaying exponentially, whereas a nonzero Wronskian is a constant times \(\Delta^{-(s+1)}\). Its analytic continuation across the positive real frequency axis defines the physical outgoing branch at lower-half-plane frequencies. This construction avoids the ambiguity of specifying a growing outgoing exponential alone on the real axis. At the limiting real frequency the Kummer solution of \eqref{eq:O} has the required \(V\to1\) on the vertical ray as well, with derivative decay. Integrating the same differential equation along that ray shows that it satisfies \eqref{eq:vol}, hence agrees by uniqueness. Continue the actual data at \(R_0\) on the fixed regular segment to \(x=1\). Analytic parameter dependence and compact Gronwall bounds, followed by Cauchy's estimate in \(\eps\), give actual versus limiting value and derivative differences \(O(\eps)\) at \(x=1\).

\subsection{Logarithmic propagation and the true determinant}
For an equation \(u^2R''+a_E(u)uR'+b_E(u)R=0\), use the vector
\[
 Y=(u^{-P_0}R,\ u^{-P_0}(uR'-P_0 R))^T.
\]
Its matrix for the variable \(\log u\) is
\[
 {\cal B}=\begin{pmatrix}0&1\\
 -[P_0(P_0-1)+a_EP_0+b_E]&1-a_E-2P_0
 \end{pmatrix}.
\]
The Euler limit is \(B_*=\left(\begin{smallmatrix}0&1\\-d^2&0\end{smallmatrix}\right)\) with bounded propagator in both real log directions, since \(d\) is real and nonzero. For the inner equation over \(2\le z\le\eps^{-1/2}\) the true rational coefficients give
\begin{align}
 \norm{{\cal B}_{\rm in}^0-B_*}&\le L_0/z,&
 \norm{{\cal B}_{\rm in}^\eps-{\cal B}_{\rm in}^0}&\le L_0\eps z .
 \label{eq:ib}
\end{align}
Indeed \(a_E=2(s+1)z^2/(z^2-1)\); \(K/\eps=O(z)\) and its change from the limit is \(O(\eps z^2)\). Since \(z^2-1\) is comparable to \(z^2\), the squared \(K\) term and spin slope term change by \(O(\eps z)\); the other coefficients have the same or smaller error. Similarly for \(\sqrt{\eps}\le x\le1\),
\begin{align}
 \norm{{\cal B}_{\rm out}^0-B_*}&\le L_0x,&
 \norm{{\cal B}_{\rm out}^\eps-{\cal B}_{\rm out}^0}&\le L_0\eps/x .
 \label{eq:ob}
\end{align}
Here \(K=mx(1+x/2)+O(\eps)\), \(\Delta/x^2=1-\eps^2/x^2\), so the divided potential difference is \(O(\eps/x)\); the other differences are no larger. Both limiting error integrals in log coordinate are bounded by \(L_0\); the actual-minus-limit integrals are at most \(L_0\sqrt{\eps}\). This explicitly avoids a logarithmic accumulation from the leading oscillatory Euler matrix.

Let \(K_*\) bound its propagator and \(C_i\) bound the above initial norms and their \(O(\eps)\) difference constants. Variation of constants around \(B_*\) bounds actual and limiting propagators by \(K_T=K_*\exp(2K_*L_0)\) on each directed interval. The true difference equation then yields at the overlap endpoints
\[
 \norm{Y^\eps-Y^0}\le C_iK_T\eps+C_iK_T^2L_0\sqrt{\eps}.
\]
This includes the backwards outer propagation. At the common point \(x=\sqrt{\eps}\), \(z=\eps^{-1/2}\), the limiting connection corrections from \eqref{eq:I} and \eqref{eq:O} are \(O(\sqrt{\eps})\). Transform to the eigenbasis \((1,\pm\ii d)^T\) of \(B_*\), and multiply the inner vector by \(2^{P_0}\) to account for \(t=(z-1)/2\). The two actual coordinate vectors differ by \(O(\sqrt{\eps})\) from
\[
 U_{\rm in}=(I_+(x/(2\eps))^{\ii d},I_-(x/(2\eps))^{-\ii d}),\qquad
 U_{\rm out}=(O_+x^{\ii d},O_-x^{-\ii d}).
\]
Their collinearity is exactly the physical Wronskian-zero condition: the log derivatives in \(z\) and \(x\) coincide, and the difference of normalizations is a nonzero scalar. These leading vectors are uniformly bounded by the compact gamma coefficients because all displayed powers have modulus one. For a common bound \(C_A\) on the coordinate errors divided by \(\sqrt{\eps}\), and \(A_{\max}\ge1\) on the leading vector norms, determinant multilinearity gives error at most
\[
 C_W\sqrt{\eps},\qquad C_W=2A_{\max}C_A+C_A^2 .
\]
Such a finite \(C_A\) follows from the explicit propagation bounds and the convergent two-power connection series on a fixed small radius for \(x\) or \(1/t\), including their first log derivatives. This is a uniform full-equation comparison on the complex frequency disks, not a finite-spin residual.

\section{Reflection equation and persistence of the two roots}\label{sec:roots}
The leading determinant is \(I_+O_-(2\eps)^{-\ii d}-I_-O_+(2\eps)^{\ii d}\). Dividing by its nonzero \(I_+O_+\) and a unit phase, its zero is \(I_-/I_+=(O_-/O_+)(2\eps)^{-2\ii d}\). From \eqref{eq:I}, \eqref{eq:O} this is
\begin{equation}\label{eq:gamma}
 \frac{\Gamma(-n+2\ii d-\ii b)}{\Gamma(-n-\ii b)}
 ={\cal C}_{\eps},\quad
 {\cal C}_{\eps}=(-\ii m)^{-2\ii d}(2\eps)^{-2\ii d}
 \left(\frac{\Gamma(2\ii d)}{\Gamma(-2\ii d)}\right)^2
 \prod_{\sigma=\pm1}
 \frac{\Gamma(1/2+\sigma s-\ii m-\ii d)}
      {\Gamma(1/2+\sigma s-\ii m+\ii d)}.
\end{equation}
This agrees with the reflected matched equation of \cite[(S14)--(S15)]{zhang} up to a unit phase \(1+O(\eps^2)\) from \(4\eps^2\) versus \(8(1-a)\). The factor \((-\ii m)^{-2\ii d}\) has modulus \(e^{-\pi d}\). Write \(b_*=\ii{\cal C}_{\eps}/\Gamma(2\ii d)\), \(B=|b_*|\), whose phase winds but whose amplitude is fixed. The recurrence of \(\Gamma\) gives
\[
 |\Gamma(-3/2-\ii v)\Gamma(5/2-\ii v)|
 =|\Gamma(1/2-\ii v)|^2=\pi/\cosh(\pi v).
\]
Using \(|\Gamma(2\ii d)|^2=\pi/(2d\sinh(2\pi d))\) in \eqref{eq:gamma} gives
\[
 B=\sqrt{\frac{d}{\pi}(1-e^{-4\pi d})}
       \frac{\cosh(\pi(m-d))}{\cosh(\pi(m+d))}.
\]
Because \(1.9<d<2.4,m=2\), the prefactor is between \(2/3\) and one, the ratio is between \(\frac12e^{-2\pi\min(m,d)}\) and \(2e^{-2\pi\min(m,d)}\). Hence \(B_{\min}<B<B_{\max}<2\cdot10^{-5}\).

We need to retain the actual nonlinear reflected-root correction, not only the first-order coefficients. Recurrence in \eqref{eq:gamma} yields \(b=T_n(b)\), with
\[
 T_0=b_*{\cal G}(b),\quad
 T_1=b_*\frac{1-2\ii d+\ii b}{1+\ii b}{\cal G}(b),\qquad
 {\cal G}(b)=\frac{\Gamma(1-\ii b)\Gamma(2\ii d)}{\Gamma(2\ii d-\ii b)}.
\]
On \(|b|\le10^{-3}\), the digamma recurrence and
\(\psi(1+v)=-\gamma_E+\sum_{j\ge1}v/[j(j+v)]\) give
\(|\psi(2\ii d-\ii b)|<10,\ |\psi(1-\ii b)|<1\).
For the former use \(|v|\le4.801,\operatorname{Re}v\ge-.001,|v|\ge3.799\)
and \(\sum j^{-2}<1.65\). Consequently \(|{\cal G}|\le e^{.012}\) and
\(|{\cal G}'|\le12e^{.012}\).
The rational prefactor and its derivative have magnitudes less than five on the disk. Both \(|T_n'|\le100B\). The first-order centers are \(b_0^{\rm lin}=b_*\), \(b_1^{\rm lin}=(1-2\ii d)b_*\). On the circles \(|b-b_n^{\rm lin}|=.05B\) we have \(|b|<6B\) and thus
\[
 |T_n(b)-b_n^{\rm lin}|\le600B^2<.012B,\qquad
 |b-T_n(b)|>.038B.
\]
This controls the two matched higher-reflection terms uniformly in the phase.

For the actual Wronskian normalize its determinant error by the same nonzero gamma factors. Explicitly set
\[
 C_h=\frac{\Gamma(-2\ii d)\Gamma(b_h)}{\Gamma(2\ii d)\Gamma(a_h)},\quad
 H_0(b)=-\ii\frac{\Gamma(2\ii d-\ii b)}{\Gamma(1-\ii b)},\quad
 H_1(b)=\ii(1+\ii b)\frac{\Gamma(-1+2\ii d-\ii b)}{\Gamma(1-\ii b)} .
\]
The left side of \eqref{eq:gamma} minus \({\cal C}_\eps\) equals \(H_n(b)(b-T_n(b))\) by recurrence, and \(I_-/I_+\) equals \(C_h\) times that gamma ratio before subtraction. Dividing the actual determinant by \(I_+O_+C_hH_n\) and the unit phase with the corresponding sign gives
\begin{equation}\label{eq:full}
 {\cal F}_n(\eps,b)=b-T_n(b)+{\cal E}_n(\eps,b),\qquad
 \sup_{|b|\le .001}|{\cal E}_n|\le C_*\sqrt{\eps}.
\end{equation}
All displayed normalizers are analytic nonzero on the disks; their minimum modulus is strictly positive. Thus \(C_*\) can be taken to be \(C_W\) divided by that minimum, independent of winding phase. The normalized equation is analytic in \(b\) for fixed positive \(\eps\) and retains the exact \(A(c)\) in the actual determinant. Choose \(\eps_0\) in the common domains of all preceding estimates and
\[
 \eps_0\le \left(\frac{B_{\min}}{100\max(1,C_*)}\right)^2 .
\]
On each circle the full error compared to \(b-b_n^{\rm lin}\) is at most \(.012B+.01B<.05B\). Rouch\'e gives exactly one root with multiplicity, hence simple, in each moving disk. These are zeros of the actual separated boundary problem, not solely of \eqref{eq:gamma}. By simplicity and continuous centers, the roots track locally continuously in positive \(\eps\), and uniqueness patches this tracking on the stated interval.

\section{Detuning and scope}
For the actual two roots the frequency parametrization gives the exact cancellation
\[
 \frac{2\omega_0-\bar\omega_0-\omega_1}{\kappa}
 =2b_0-\bar b_0-b_1,\qquad
 \frac{-\operatorname{Im}\omega_1}{\kappa}
 =3/2-\operatorname{Im}b_1 .
\]
The center combination is \((1+2\ii d)b_*-\bar b_*\), whose modulus lies between \(B(\sqrt{1+4d^2}-1)\) and \(B(\sqrt{1+4d^2}+1)\). Four coefficient errors contribute at most \(.2B\). The true numerator scaled by \(\kappa\) therefore lies between \(2.7B\) and \(7B\); the true scaled denominator lies between one and two. This proves the theorem. The dimensionless ratio is unchanged by restoring mass units.

The lower bound is conservative compared with the published matched floor; its purpose is persistence under the uniform actual-root remainder. No evaluation of \(C_*\) or numerical spin cutoff is claimed, nor any assertion for continuation from a tabulated low-spin branch. The reflection phase persists, so the bound does not assert a single limiting value of the ratio. The conclusion concerns only the two local separated spectral roots; it does not determine nonlinear driving, mode amplitudes, source-to-field resolvents, or observational consequences.

\section*{Use of AI}
This work was developed under the author's direction with extensive assistance from generative AI in mathematical research and manuscript preparation.


\begin{thebibliography}{9}
\bibitem{zhang} A.\ Zhang, \emph{Odd-Order Nonlinear Overtone Resonances in Black Hole Ringdown}, arXiv:2612.07949v2 (2026), especially Supplement S4. \url{https://arxiv.org/abs/2612.07949v2}.
\bibitem{khera} N.\ Khera and H.\ Yang, \emph{Nonlinear Quasinormal Modes of Kerr Black Holes}, arXiv:2612.13626v1 (2026), especially Secs.\ III--IV and Appendix A. \url{https://arxiv.org/abs/2612.13626v1}.
\end{thebibliography}
\end{document}